\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.48,0.12,0.25}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={A Complete Classification of Smooth Mather Quotients},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\cA}{\mathcal A}

\newcommand{\Z}{\mathbb Z}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries DYNAMICAL SYSTEMS \quad / \quad WEAK KAM THEORY}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{14pt}\noindent{\color{ink}\huge\bfseries
A Complete Classification of\\[3pt]
Smooth Mather Quotients\par}
\vspace{8pt}
\noindent{\large\color{muted}Chain recurrence and discontinuity in cohomology}
\par\vspace{9pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{4pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\vspace{10pt}
\noindent\textbf{Abstract.}
Up to homeomorphism, the Mather quotients
of smooth autonomous Tonelli systems are exactly the nonempty compact
metrizable spaces of finite covering dimension. For each dimension
bound, one Riemannian metric arbitrarily close to flat realizes all
such spaces by varying cohomology on a line. To obtain this result
we construct a smooth autonomous Tonelli Lagrangian on a ten-torus
whose Mather quotient is homeomorphic to an interval. Next we give
a smooth chain-transitive vector field $X$ on a twelve-torus for which
the projected Aubry set of $\tfrac12|v-X|^2$ omits an open set and the
quotient is an interval. Finally, for one smooth Riemannian metric on
a fourteen-torus the projected Aubry set is the whole torus at every
class on a line except one. At that class it is proper, with interval
quotient. The union of the lifted Aubry sets over all classes is not closed.

The mechanism is a sequence of finite tests inside a smooth flow.
A path avoiding a self-similar arc at scale $2^{-16n}$ must pay at least
$2^{-35n}$ within a window of polynomial length. A parameter on the arc
varies by at most order $2^{-36n}$ at that scale. Summing over the windows
gives a lower bound on action independent of travel time. A scalar drift
estimate then replaces an explicit penalty by an extra component of the flow.

\section{The questions}\label{sec:questions}
John Mather asked whether the metric quotient of the Aubry set for
a $C^\infty$ Tonelli Lagrangian must be totally disconnected, and
whether it must have Hausdorff dimension zero
\cite[Question 3]{AIM}. Albert Fathi asked whether the projected Aubry
set of the Ma\~n\'e Lagrangian of a smooth vector field contains the
chain recurrent set \cite[Question 1]{AIM}. A third question concerns
upper semicontinuity of the Aubry set as one varies cohomology with
the dynamics fixed \cite[p.~6]{Bernard}. We answer all three questions in the negative.

Mather's earlier interval examples \cite{Mather} have finite regularity.
The smooth and low-dimensional distinctions are essential. Fathi,
Figalli and Rifford \cite{FFR} prove vanishing one-dimensional Hausdorff
measure for smooth systems in dimensions at most three, and give
stronger estimates for the stationary and periodic parts. The smooth
mechanical case at class zero also has a disconnectedness theorem
\cite{Sorrentino,FFR}. Our time-section construction has an irrational
rotation, and the kinetic example uses a \emph{nonzero} class.

\smallhead{Guide to the proof}
Sections~\ref{sec:action}--\ref{sec:obstruction} give the variational
facts and the general inequality. Sections~\ref{sec:arc}--\ref{sec:detect}
build the finite tests and verify their stability under arbitrary
small-action controls. Sections~\ref{sec:coding}--\ref{sec:base} construct
the returning trajectories and identify the quotient. That already
addresses Mather's question independently of the rest.
Sections~\ref{sec:flow}--\ref{sec:motion} give the Ma\~n\'e example and
a one-parameter perturbation. Section~\ref{sec:metric} turns the latter
into a change of cohomology. Section~\ref{sec:dimension} gives the exact
Hausdorff dimension $9/8$ of the interval examples.
Section~\ref{sec:universal} proves the classification by realizing
arbitrary closed families of compact subsets of a cube.

All examples are autonomous. For the integer-time convention in
\cite{AIM}, the synchronization argument in Corollary~\ref{cor:cube}
shows that restricting the limiting times to integers gives the
same Aubry sets and quotient metrics. Compactness, strict fiber
convexity with positive definite Hessian, and quadratic growth hold
throughout. Conservation of energy gives complete Euler--Lagrange flows.

\section{Action and recurrence}\label{sec:action}

We use the autonomous conventions of \cite{FFR}. Fix a smooth Tonelli
Lagrangian on a compact connected torus, a smooth closed form $\eta$
and the critical value $\alpha_L([\eta])$. The relevant integrand is
$\mathcal L=L-\eta+\alpha_L([\eta])$, with $\eta$ evaluated on velocity.
In this paper it will have the form
\begin{equation}\label{eq:cost}
 \mathcal L(x,v)=\tfrac12|v-V(x)|_{g_x}^2+U(x),\qquad U\ge0
\end{equation}
for a smooth metric and smooth data. Each example has a full orbit of
$V$ with $U=0$. This verifies the normalization. The integrand is
nonnegative, whereas any smaller added constant gives negative action
on a closed curve by following that orbit for a long time and returning
in one unit of time at uniformly bounded cost. Equivalently, one can
use the least constant for which there exists a dominated function.

Let $A_T(x,y)$ be the infimum of the action of $\mathcal L$ on absolutely
continuous paths from $x$ to $y$ in time $T$. Write
\[
 \Phi(x,y)=\inf_{T>0} A_T(x,y),\qquad h(x,y)=\liminf_{T\to\infty} A_T(x,y).
\]
The projected Aubry set is $\cA=\{x:h(x,x)=0\}$. The Mather quotient
is its metric quotient for $d_{\cA}(x,y)=h(x,y)+h(y,x)$.
We call the equivalence classes before taking the quotient static classes.

\begin{lem}\label{lem:action}
For \eqref{eq:cost} the following facts hold.
\begin{enumerate}
\item $\Phi$ and $h$ are finite, nonnegative and Lipschitz. If $a\in\cA$,
then $h(a,y)=\Phi(a,y)$ and $h(y,a)=\Phi(y,a)$.
\item Each static class is closed, is invariant under the flow of $V$,
and is contained in $\{U=0\}$. Recurrent points of full zero-cost orbits
are in $\cA$.
\item If $a\in\cA$, the function $\Phi(a,\cdot)$ is a backward weak KAM
solution. If $U=0$ identically, constants are also solutions.
\end{enumerate}
\end{lem}
\begin{proof}
Travel at unit speed gives $\Phi(x,y)\le C d(x,y)$. Concatenation gives
the triangle inequality and permits either end of a long path to be
modified at this cost. The full zero-cost orbit supplies a uniform
bound for long times by joining to it and leaving it in bounded time.
This proves continuity with the stated modulus. Nearly free long loops
at $a$ inserted before or after a finite path give the equalities in (1).

Given $h(a,a)=0$, take long loops with action tending to zero. On any
fixed initial or final time interval they converge uniformly to the
forward or backward $V$ orbit through $a$, by Gronwall's inequality
and the $L^2$ velocity bound. Hence $U$ vanishes along that orbit.
Discarding the interval and using continuity gives zero return cost
in the other direction as well. Concatenation proves invariance,
and continuity gives closedness. Recurrence gives long loops by a
short connection whose cost tends to zero.

For $u(y)=\Phi(a,y)$, concatenation gives $u(y)\le u(x)+A_T(x,y)$.
Taking the last $T$ units of arbitrarily long paths approaching
$h(a,y)=u(y)$ proves the reverse inequality after infimizing over $x$.
This is the backward weak KAM fixed point property for every $T$.
If $U\equiv0$, ending an exact orbit at $y$ gives the same property for
constants.
\end{proof}

\smallhead{Two useful estimates}
If a single zero-cost trajectory has one specified point as a backward
limit point and another as a forward limit point, the Peierls cost
in that order is zero, by short connections. Also, a segment of an exact zero-cost trajectory of length
one may be made to end at a point at distance $\delta$ from its terminal
point at cost $O(\delta^2)$. In flat torus coordinates add a linear
interpolation from zero to the short displacement. The velocity error
is $O(\delta)$, and $U=O(\delta^2)$ by Taylor's theorem at its zeros.
The same reasoning applies to changing the starting point. In particular
on recurrent zero-cost points one has
\begin{equation}\label{eq:quadratic}
 h(x,y)+h(y,x)\le C d(x,y)^2
\end{equation}
by applying this modification on the last unit of long returns.
A Lipschitz path consisting of such points lies in one static class,
by subdivision. These elementary arguments also work for constant
positive time rescalings of the zero-cost trajectories.

\section{An inequality for paths at many scales}\label{sec:obstruction}

Let $Z$ be a compact metric space and $K\ne\varnothing$ a compact subset.
Fix $b>1$, $p\ge2$ and $\tau:K\to\R$ such that
\begin{equation}\label{eq:flat}
 |\tau(k)-\tau(k')|\le C\,d(k,k')^p \quad(k,k'\in K).
\end{equation}
Consider finite paths $z_0,\ldots,z_m$ in $Z$ with nonnegative costs
$a_0,\ldots,a_{m-1}$. Write $A(I)=\sum_{j\in I}a_j$ for integer intervals
$I\subset[0,m)$, and $A$ for the total. Assume
$d(z_i,z_{i+1})\le C\sqrt{a_i}$. Let $H_n$ be positive integers and
$e_n>0$ for $n\ge n_0$. Suppose that each interval $I=[i,i+H_n)$ in the
path satisfies the implication
\begin{equation}\label{eq:test}
 A(I)\le e_n\quad\Longrightarrow\quad
 \max_{i\le j\le i+H_n}d(z_j,K)\le C_0 b^{-n}.
\end{equation}
All constants are independent of $m$ and the path. Such an implication
says that a long enough visit away from $K$ has a definite cost at its
own scale. The test intervals need not be disjoint or nested.

\begin{thm}[Summation of the costs]\label{thm:charge}
Assume that
\begin{equation}\label{eq:budget}
 \sum_{n\ge n_0}\frac{H_n b^{-pn}}{e_n}<\infty .
\end{equation}
For any choices of nearest points $k_i\in K$ we have
\begin{align}
 \sum_{i=0}^m d(z_i,K)^p
 +\sum_{i=0}^{m-1}|\tau(k_{i+1})-\tau(k_i)|
 &\le C_1\big(A+\rho(m)\big),\label{eq:summation}\\
 \rho(m)&=(m+1)\sum_{n:H_n>m} b^{-pn} .\nonumber
\end{align}
In particular $\rho(m)\to0$ if $H_n$ grows at most polynomially.
If $z_0\in K$ and $\sup_n b^n\sqrt{H_n e_n}<\infty$, one may take
$\rho=0$.
\end{thm}
\begin{proof}
Put $N_n=\#\{j:d(z_j,K)>C_0 b^{-n}\}$, enlarging $C_0$ when needed.
If $H_n\le m$, assign to each such $j$ the interval starting at
$\min(j,m-H_n)$ of length $H_n$. It has cost $>e_n$. An edge belongs to
at most $2H_n+1$ assigned intervals counting repetitions, so
$N_ne_n\le(2H_n+1)A$. For $H_n>m$ use $N_n\le m+1$. In the last case
of the theorem, $A\le e_n$ then implies $N_n=0$ by Cauchy--Schwarz,
and otherwise $N_n\le H_n A/e_n$.

On the bounded range $0\le r\le\diam Z$ we have
$r^p\le C\sum_{n\ge n_0} b^{-pn}\ind_{\{r>C_0 b^{-n}\}}$
by taking the first nonzero term. Summing proves the estimate for distances.
The estimate for variation follows by \eqref{eq:flat}, the triangle inequality
through $z_i,z_{i+1}$ and $d(z_i,z_{i+1})^p\le C'a_i$.
\end{proof}

We will use
\begin{equation}\label{eq:parameters}
 b=2^{16},\qquad p=9/4,\qquad e_n=2^{-35n},\qquad H_n=O(n^{12}).
\end{equation}
Here $b^{-pn}/e_n=2^{-n}$. A single predetermined test scale would
give a bound growing linearly in the duration of a path. The estimate
\eqref{eq:summation} is uniform even if a competitor takes arbitrarily
long to move between two points of $K$.

\section{An arc and a reversible test}\label{sec:arc}

We construct $K$ with an extra separation property that allows a test
of membership to reuse three real coordinates arbitrarily often.

\begin{lem}\label{lem:arc}
For $b,p$ in \eqref{eq:parameters}, there is an arc $K=\gamma([0,1])$
in $\R^3$, with endpoints $o=0$ and $e=(1,0,0)$, such that
\begin{equation}\label{eq:bi}
 c|t-s|^{1/p}\le|\gamma(t)-\gamma(s)|\le C|t-s|^{1/p}.
\end{equation}
It is the attractor of $M=b^p=2^{36}$ ordered similarities
$F_j(w)=(v_j+O_j w)/b$ with $v_j\in\Z^3$ and $O_j$ signed permutation
matrices of determinant one. Write $F_P=F_{j_1}\circ\cdots\circ F_{j_n}$
for a word $P=j_1\cdots j_n$. For any two different words $P,Q$ of
the same length $n$,
\begin{equation}\label{eq:tail}
 |F_P(w)-F_Q(w)|\ge b^{-n}/5
 \quad\text{if}\quad \dist(w,[o,e])\le1/4 .
\end{equation}
Moreover $K\subset\{w:\dist(w,[o,e])\le1/8\}$.
\end{lem}
\begin{proof}
Before scaling, follow the integer $x$-axis from $0$ to $b$. At each of
the $b/2$ levels $b/4\le x<3b/4$ replace the vertex by a simple path
visiting $2b^{5/4}-1$ vertices in the transverse square
$\{0,\ldots,2b^{5/8}-1\}^2$. Take the indicated initial part of a
row-by-row snake starting at the origin and reverse it on alternate
levels. Connect consecutive levels by unit steps in $x$. The last
transverse path ends at the transverse origin. There are exactly
$b+(b/2)(2b^{5/4}-2)=M$ unit edges. Use each starting vertex $v_j$
and a signed permutation $O_j$ carrying $e$ to the oriented edge,
choosing the spare signs to give determinant one.

After division by $b$ the images under all $F_j$ of the double cone
\[
 0\le x\le1,\qquad |(y,z)|\le\tfrac14\min(x,1-x)
\]
lie in that cone. This is immediate along the initial and final straight
parts. For edges in or joining the middle levels the transverse distance
is at most $2\sqrt2\,b^{-3/8}+1/(8b)<0.045$, while the axial
distance from an end is at least $1/4-2/b$. Nonadjacent image cones
have distance at least $3/(4b)$, since disjoint unit lattice edges
have distance at least one. Adjacent cones intersect only at their
shared end, with rays from that point separated by an angle at least
$\pi/2-2\arctan(1/4)$.

Replacing each of $M$ equal parameter intervals with the corresponding
image of a continuous path from $o$ to $e$ is a contraction in the
uniform norm. Its fixed path lies in the cone. At the left endpoint
the two bounds in \eqref{eq:bi} follow by removing repeated first
intervals until the point lies in the union of the other children,
a positive distance from $o$. The same holds at the right endpoint.
For two parameters, remove common initial intervals. Nonadjacent children
give the bounds by separation and diameter. For adjacent ones use the
angle bound and add the two endpoint estimates at their shared vertex.
Removing one interval scales lengths by $b$ and parameter distances by
$M$, proving \eqref{eq:bi} and injectivity.

At level $n$ the ordered segments $F_P([o,e])$ form a path of lattice
edges of mesh $b^{-n}$. Its vertices are the images of the successive
subdivision parameters and hence all distinct. Nonadjacent segments have
distance at least the mesh. On consecutive segments the two points at
the same relative position $t$ have distance at least
$b^{-n}\sqrt{(1-t)^2+t^2}$. Indeed the directions agree or are orthogonal.
Approximating $w$ by its nearest point on $[o,e]$ costs at most half a
mesh in total, and $1/\sqrt2-1/2>1/5$. This proves \eqref{eq:tail}.
\end{proof}

Set $\tau=\gamma^{-1}$, so \eqref{eq:flat} holds. An \emph{address}
$\omega=(j_1,j_2,\ldots)$ specifies the point in all its successive
images $F_{j_1\cdots j_n}(K)$. The address space with its product topology
maps continuously onto $K$. Write $\pi\omega$ for its point.

\subsection{The elementary operations}

One coordinate $z\in[-2,2]^3$ remains fixed. Another $w\in[-4,4]^3$
can change. The finite alphabet consists of the following affine
operations on $w$. The last two types allow a choice of letter $j$.
\[
\begin{array}{c|ccccc|cc}
 \text{type} & I&C&E&A&S&R_j&D_j\\ \hline
 w\mapsto & w&w/b&bw&w+z&w-z& F_j^{-1}(w)&F_j(w)
\end{array}
\]
A letter of type $D$ also requires its input to satisfy
$\dist(w,[o,e])\le 1/5$. A test of order $n$ has the prescribed types
\begin{equation}\label{eq:word}
 C^{n+1}\ A\ R^n\ D^n\ S\ E^{n+1}.
\end{equation}
An arbitrary number of idle steps $I$ and complete tests can be inserted
between the operations. We always use finite nesting.

\begin{lem}[Exact tests]\label{lem:exact}
Assume that all states of a test including its ends satisfy
$\norm{w}_\infty\le5$ and that all $D$ inputs have distance at most
$1/4$ from $[o,e]$. Then the test is the identity on the starting state,
each list of $D$ letters reverses its list of $R$ letters, and for the
outer test $\dist(z,K)\le 12b^{-n}$.
Conversely if $z=\pi\omega$, choose the first $n$ digits of $\omega$
for every order-$n$ test and reverse them. From every initial
$\norm{w}_\infty\le4$, all steps stay in the original box and meet the
original input restrictions. This holds for arbitrary finite nesting.
\end{lem}
\begin{proof}
By induction delete the completed inner tests. Write $w_0,w_1$ for
the starting and ending states and $w_*$ for the value just before
the first $D$. If $P$ is the list read and $Q$ the reverse of the
list used to return, direct substitution gives
\[
 F_P(w_*)=z+b^{-n-1}w_0,\qquad F_Q(w_*)=z+b^{-n-1}w_1.
\]
Their distance is at most $10\sqrt3\,b^{-n-1}$, so \eqref{eq:tail}
forces $P=Q$. Thus $w_0=w_1$. Comparison with $F_P(o)\in K$ gives the
distance bound. Conversely the $k$th read gives a point of $K$ plus
an error of norm at most $4\sqrt3\,b^{k-n-1}$. All these states meet
even the $D$ restriction. The return visits the same states in reverse,
and the contractions and their inverses preserve the stated bounds
along the test. Apply this argument recursively at each insertion.
\end{proof}

\section{Scheduling all the tests}\label{sec:clock}

Write $\theta\in\T=\R/\Z$, $T\theta=\theta+\alpha$, where
$\alpha=(\sqrt5-1)/2$. For integers $n\ge16$ let
\[
 L_n=4n+4+\lfloor n/16\rfloor,\qquad
 \delta_n=10^{-9}n^{-6}.
\]
We will prescribe one type at every point of certain open arcs. A point
of the circle outside all prescribed arcs is called free.

\begin{lem}\label{lem:schedule}
There are open arcs $J_n$ of radius $\delta_n$ with the following
properties.
\begin{enumerate}
\item All $L_n$ arcs $T^iJ_n$ for $0\le i<L_n$ at the same stage
have disjoint closures. Each has one prescribed type and overlapping
arcs always prescribe the same type.
\item Whenever an orbit starts in $J_n$, the next $L_n$ slots, including
the starting slot, are the order-$n$ test \eqref{eq:word} with idle steps
and earlier tests inserted. The slots of earlier tests may themselves
be nested. Each of the $L_n$ slots has its own stage-$n$ prescription,
including those inherited from earlier tests.
\item The free set has positive Lebesgue measure. Any orbit visiting it
unboundedly in both time directions decomposes into free slots and
finite maximal tests, with the indicated insertions.
\item From any phase one hits the concentric arc of radius $\delta_n/4$
within $P_n=O(n^{12})$ nonnegative steps.
\end{enumerate}
\end{lem}
\begin{proof}
For the distance to the nearest integer one has
$\norm{q\alpha}_{\T}\ge 1/(4q)$ for $q\ge1$. Indeed the product of
$q\alpha-m$ and its algebraic conjugate is a nonzero integer, and the
conjugate has absolute value at most $4q$ for nearest $m$. This ensures
disjointness within a stage. The sum of lengths of all slots is bounded by
$\sum_{n\ge16}2L_n\delta_n<10^{-6}$.

Choose the center at stage $n$ by averaging over the circle.
Exclude the positions where the first or the last slot center belongs to
any old arc, a set of measure at most $2\cdot10^{-6}$. The expected number
of occupied centers is at most $10^{-6}L_n$, so the set where this number
exceeds $\lfloor n/16\rfloor$ has measure at most $80\cdot10^{-6}$.
Indeed the first excluded count is greater than $n/16$, so Markov's
inequality gives this bound using $L_n\le5n$.
Finally exclude every position with any of its $L_n$ centers within
$3\delta_n$ of any old endpoint. The measure excluded here is at most
$12\delta_n L_n\sum_{16\le j<n} L_j<1/10$. We may even exclude
positions having a center in any previous slot of order $j>\sqrt n$,
at additional cost at most
$L_n\sum_{j>\sqrt n}2L_j\delta_j<1/10$, summing only over stages
$j\ge16$. Make this further exclusion for Section~\ref{sec:dimension}.
Thus a center remains.
Membership in every old arc is constant throughout each new slot,
and the two extreme slots are untouched.

In orbit time an earlier test meeting this new block lies entirely
inside it. Otherwise it would occupy one of the extreme slots. By
induction two intersecting test blocks are nested, since same-stage
occurrences are disjoint. The occupied slots are the union of complete
maximal earlier blocks. Put \eqref{eq:word} in the first $4n+4$ vacant
slots in order and fill the remaining vacancies with $I$. Copy the old
types on all occupied slots. This proves the first two assertions.
Every occupied orbit time belongs to a test occurrence since each slot
is a translate of a starting arc. Between successive free times only
finitely many stages can occur, as their lengths tend to infinity.
This proves the decomposition.

For the last assertion, by the pigeonhole principle there is
$1\le q\le Q=\lceil 16/\delta_n\rceil$ with
$1/(4Q)\le\norm{q\alpha}_{\T}\le1/Q$. Taking up to $4Q+1$ successive
steps of this size in the resulting direction covers a full turn with
gaps at most $1/Q$. Thus one can take $P_n=Q(4Q+1)$.
\end{proof}

A distinction in this construction will matter for stability. An arc at
an old stage can be visited very close to its boundary. To enforce a new
test we use the fresh prescription on \emph{each} translate of its own
starting arc. Hence a visit to the inner quarter of this arc enforces
the whole test with a margin controlled by the new stage alone.

\section{Smooth realization on a torus}\label{sec:realization}

The section has coordinates $(\theta,z,w,u,v)$ with dimensions
$1,3,3,1,1$. Use the unit circle for $\theta$ and flat coordinate tori
of side $100b$ for all other entries. Call this section $S$ and put
$B=S\times\T$ with time coordinate $t$ on the last circle.
The large periods just provide coordinate charts containing the boxes
below. Write $Z$ for the torus of the $z$ coordinate. It contains $K$
isometrically.

Number the individual letters $\ell=1,\ldots,N$, set $d_\ell=3\ell$,
$H=4N+4$, and use the strips
\[
 u\in U_\ell=[d_\ell/H,(d_\ell+1)/H],\qquad v\in[0,1].
\]
The remaining admissibility conditions in strip $\ell$ are
$\norm z_\infty\le2$, $\norm w_\infty\le4$ and, for a $D$ letter,
$\dist(w,[o,e])\le1/5$. These conditions, without any phase restriction,
define disjoint compact sets $B_\ell\subset S$.

\begin{lem}\label{lem:susp}
There is a smooth vector field $V$ on $B$ with $\dot t=1$, $\dot z=0$
and all coordinates of $S$ at rest for $0\le t\le1/4$. The return map
$F$ at $t=0$ acts by $T$ on $\theta$ everywhere and near each $B_\ell$
by
\begin{equation}\label{eq:symbols}
 z'=z,\qquad w'=G_\ell(z,w),\qquad
 u'=Hu-d_\ell,\qquad v'=(v+d_\ell)/H ,
\end{equation}
where $G_\ell$ is the operation in Section~\ref{sec:arc}. On each strip
these formulas hold in the large coordinate charts, without wrapping.
\end{lem}
\begin{proof}
First ignore the terms $\pm z$ in $A,S$ and the $\theta$ rotation.
In the five coordinates $(w,u,v)$ use the boxes with
$\norm w_\infty\le5$, $Hu-d_\ell\in[-1/4,5/4]$,
$v\in[-1/4,5/4]$. They are disjoint by $u$. Their specified affine
images are disjoint by $v$, and are contained strictly in the chart.
The linear parts have positive determinant.

Here are details of extension to an isotopy. Slightly enlarge the boxes
while preserving both disjointness properties. Shrink all of them about
their centers, move their centers first to distinct auxiliary points and
then to their target centers, one at a time along smooth paths missing all
stationary centers. Such paths exist inside an open rectangular chart in
dimension at least two. The finitely many paths have positive clearance
from those stationary centers and the chart boundary. At the target centers
change each linear part along a path in the positive-determinant linear
group, still at the small scale. Choose the shrink factor sufficiently
small for the moves and these bounded paths of matrices. Finally expand
inside the disjoint target boxes. This gives a smooth family of embeddings
of the enlarged boxes, using smooth time changes constant near the ends
of each step. On their images the reparametrized velocities define a
time-dependent vector field. Multiply there by transported smooth cutoffs
equal to one near the original boxes and supported inside the enlargements.
Extension by zero and integration realize the affine prescriptions on
neighborhoods of the original boxes.

Now add the translations in $w$ for $A,S$ by a shear depending on the
target $v$ and on $z$. Use disjoint cutoffs in the target $v$ intervals
and a smooth periodic vector equal to $z$ on a neighborhood of the
specified $z$ box. This shear has a linear isotopy in its size. Include
the constant rotation in $\theta$, leaving $z$ fixed throughout. Run the
isotopy in a compact subinterval of $(1/4,1)$, smoothly at rest before
and after it, and add $\dot t=1$.
\end{proof}

There is a smooth nonnegative function $W$ on $S$ with the following
properties.
\begin{enumerate}
\item Its zeros lie in the $B_\ell$. Within these sets $W=0$ precisely
when all prescriptions at $\theta$ are obeyed.
\item On a fixed neighborhood of $B_\ell$, a wrong type at a point in
the concentric half of any stage-$n$ slot costs $W\ge2^{-n}$.
\item There are truncations $0\le W^{(j)}\le W$ enforcing only stages
$n\le j$ with the same box constraints, converging in $C^\infty$ to $W$.
\end{enumerate}
Indeed, take a smooth nonnegative function zero exactly on $\bigcup B_\ell$.
For any closed set this can be made by summing positive bumps on a
countable cover of its complement, taking the $j$th term of $C^j$ norm at
most $2^{-j}$. Use disjoint smooth cutoffs equal to one on neighborhoods
of the $B_\ell$. For each wrong type add, multiplied by its strip cutoff,
a bump of height $2^{-n}$ on the corresponding slot, positive inside,
one times its height on the concentric half, and zero outside. Use one
fixed smooth shape rescaled by $\delta_n$. The $C^k$ norms at stage $n$
sum to at most $C_k L_n2^{-n}\delta_n^{-k}$, a summable sequence for
every $k$. Truncate this last series to obtain $W^{(j)}$.

Choose $0\le\chi\le1$ smooth, supported inside $(0,1/4)$, of positive
integral. On $B$ let
\[
 U(x,t)=\chi(t)W(x),\qquad U^{(j)}(x,t)=\chi(t)W^{(j)}(x),
 \qquad x\in S .
\]
Thus $U$ tests the section state during an interval in which the
uncontrolled section coordinates are constant. All functions and fields
from here on are smooth on compact manifolds.

\smallhead{Coding both time directions}
For any two-sided sequence of letters $(\ell_i)_{i\in\Z}$ the unique
bounded coordinates in the strips satisfying \eqref{eq:symbols} are
\begin{equation}\label{eq:horseshoe}
 u_i=\sum_{j\ge0}d_{\ell_{i+j}}H^{-j-1},\qquad
 v_i=\sum_{j\ge1}d_{\ell_{i-j}}H^{-j}.
\end{equation}
They lie in $U_{\ell_i}\times[0,1]$. This follows by substitution
and iteration. Their dependence on the sequence is continuous.
We will use \eqref{eq:horseshoe} to construct exact orbits. For the lower
bound on cost we will use the actual letter at every step separately.

\section{The cost of evading the tests}\label{sec:detect}

We prove the estimate even with an eighth power of the smooth penalty.
For an absolutely continuous path $\xi:[0,T_*]\to B$, write
\begin{equation}\label{eq:basecost}
 D(\xi)=\int_0^{T_*}\big(|\dot\xi-V(\xi)|^2+U(\xi)^8\big)\dd s .
\end{equation}

\begin{lem}[Sampling]\label{lem:sampling}
If $D(\xi)$ is sufficiently small, a long path can be sampled at consecutive
integer values of its lifted $t$ coordinate, with unsampled initial and
final pieces of length at most two each. A full step has duration in
$[1/2,2]$. With sampled section states $x_i$ and costs $a_i$ given by
\eqref{eq:basecost} on the full steps,
\begin{equation}\label{eq:step}
 d(x_{i+1},F x_i)\le C\sqrt{a_i},\qquad W(x_i)\le C a_i^{1/8}.
\end{equation}
If both ends are on the section and $T_*$ is large, the actual endpoints
may be used.
\end{lem}
\begin{proof}
On every subinterval of length $\ell$ and cost $a$, the lifted time
increment differs from $\ell$ by at most $\sqrt{\ell a}$. Hence the
first successive hits of the intervening integer levels work, and the
last hit may be replaced by the endpoint when its level is integral.
The bound also gives $|\ell-1|\le\sqrt{2a}$ on a full step. By the
Lipschitz bound on $V$ and Gronwall's inequality, the path differs from
the exact trajectory from that step's start by at most $C\sqrt a$
throughout the step. This proves the first inequality. On an interval
of fixed positive length within the first quarter of an exact step,
$U$ is at least $cW(x_i)$ for some $c>0$. By Lipschitz continuity of
$U$, the $L^8$ bound along the path there gives
$cW(x_i)\le C(a_i^{1/8}+\sqrt{a_i})$.
\end{proof}

\begin{lem}[Detection]\label{lem:detection}
For all sufficiently large $n$, put $H_n=P_n+L_n+1$ with $P_n$ as in
Lemma~\ref{lem:schedule}. If $H_n$ successive steps satisfy
\eqref{eq:step} and have total cost at most $2^{-35n}$, then the
$z$ coordinates throughout those steps, including the final sample,
are within $C b^{-n}$ of $K$.
\end{lem}
\begin{proof}
Relabel the steps starting at zero. The $z$ coordinate changes by at
most $C\sqrt{a_i}$ and $\theta$ follows the rotation with errors of
this same size. Throughout the block the total variation of $z$ and the
maximum phase error relative to exact rotation are bounded by
\begin{equation}\label{eq:clockerror}
 \Delta_n=C\sqrt{H_n}\,2^{-35n/2}=o(b^{-n}).
\end{equation}
Since $W(x_i)\le C2^{-35n/8}$, compactness puts every sampled input
in disjoint fixed neighborhoods of the $B_\ell$ where the formulas and
penalty bounds apply. Shrink these neighborhoods in advance to ensure
$\norm w_\infty<9/2$ and $\dist(w,[o,e])<9/40$ at $D$ inputs.
The exact rotation hits the inner quarter of $J_n$ within $P_n$ steps.
The next $L_n$ input phases are inside the corresponding concentric
halves, since $\Delta_n<\delta_n/4$. Thus every type of the scheduled
block is correct, by $C2^{-35n/8}<2^{-n}$. This includes every slot
occupied by an earlier test.

It remains to show that errors in this particular block cannot conceal
a wrong return. Use the actual sequence of its $L_n$ letters. Starting
at the sampled $w$ at the beginning of the test, replay just their affine
operations in $\R^3$ with $z$ frozen at its value there. At each step
the sampled $w$ satisfies the affine formula with an additive error at
most $C(\sqrt{a_i}+\Delta_n)$. Indeed the terms involving $z$ are
translations, and \eqref{eq:symbols} and the sampled states are in the
charts. The extra step in $H_n$ ensures that even the output of the
last operation of the test is among the sampled inputs near the boxes.

The linear parts on $w$ are orthogonal matrices times powers of $b$.
In the outer word without insertions the cumulative exponents range
from $-n-1$ to $0$, starting and ending at $0$. Any consecutive segment
of that word therefore has norm at most $b^{n+1}$. In the actual block
there are at most $\lfloor n/16\rfloor$ additional slots. The outer
slots in any segment are consecutive in the outer word, and each
additional slot increases the exponent by at most one. Every product
on a segment has norm at most $b^{n+1+\lfloor n/16\rfloor}$.
Consequently the uniform replay error is bounded by
\begin{equation}\label{eq:replay}
 C L_n b^{n+1+\lfloor n/16\rfloor}\Delta_n
 \le C' n^7\,2^{-n/2}=o(1).
\end{equation}
In particular the exact replay meets the enlarged bounds of
Lemma~\ref{lem:exact}. The test gives distance at most $12 b^{-n}$
at its start. Now \eqref{eq:clockerror} proves the assertion throughout.

\end{proof}

\begin{prop}[Two consequences of the bound]\label{prop:core}
There is a constant $C$ such that the following hold.
\begin{enumerate}
\item For paths of sufficiently large duration with both endpoints on
the section over $K$,
\begin{equation}\label{eq:chargebase}
 |\tau(z_{\rm end})-\tau(z_{\rm start})|\le C D(\xi).
\end{equation}
\item If $D(\xi_j)\to0$ and durations tend to infinity, then all the
$z$ coordinates along each path approach $K$ uniformly and the variation
between the $\tau$ values of \emph{any} two nearest points to any two
positions tends to zero.
\end{enumerate}
\end{prop}
\begin{proof}
For large cost the first bound is immediate by boundedness.
For small cost use Lemma~\ref{lem:sampling}, Lemma~\ref{lem:detection}
and Theorem~\ref{thm:charge} with \eqref{eq:parameters}.
In the second assertion the number of full steps tends to infinity.
By \eqref{eq:summation}, the largest sampled distance to $K$ tends
to zero and so does the sum of absolute changes of the nearest-point
values. Any unsampled point is within $C\sqrt{D(\xi_j)}$ in the $z$
coordinate of a sample, since $\dot z=0$ for $V$. The assertion follows
by \eqref{eq:flat} and the triangle inequality.
\end{proof}

\section{Realizing zero and small costs}\label{sec:coding}

We first construct actual trajectories on $B$. Fix one phase
$\theta_*$ which is free, avoids all slot endpoints under iteration,
and has the following recurrence property. For the full schedule and
for each schedule truncated to stages at most $j$, record at every time
the free symbol or the prescribed operation. At $R$ and $D$ also record
which digit position of the corresponding word it uses, numbering $D$
in reverse. For each fixed schedule there are arbitrarily large positive
and negative return times to the free set for which the phase approaches
$\theta_*$ and these records agree on arbitrarily long centered windows.

Such phases have full measure in the free set. Indeed almost every
free phase visits that set unboundedly in both time directions by
Poincar\'e recurrence. The records on this invariant full-measure part
of the union of the iterates of the free set are measurable by
Lemma~\ref{lem:schedule}. All assignments in a finite gap between
free times are made by finitely many stages. Apply recurrence in both
directions to intersections of the free set, finite record cylinders
and a countable base of phase intervals, for the countably many schedules.
Remove also the null set of endpoint orbits. This choice is independent
of the address.

\begin{lem}\label{lem:codes}
For every address $\omega$ and $w_0\in[-4,4]^3$ there is a section
state $p(\omega,w_0)$ at $\theta_*$ over $z=\pi\omega$ with $w=w_0$,
continuous in its two arguments. Its orbit is recurrent in both directions
and has $U=0$. All these states over one $z$ are in the same static
class for $\tfrac12|\dot\xi-V|^2+U$.

Moreover every bi-recurrent section state at $\theta_*$ on an entire
orbit with $U=0$ lies in one of these classes.
\end{lem}
\begin{proof}
Use $I$ in free slots. In every test use the indicated digits of
$\omega$ and their reverse. Prescribe $w=w_0$ at all free times.
Between them the successive complete blocks restore this value by
Lemma~\ref{lem:exact}. This constructs a bi-infinite admissible orbit,
with the remaining coordinates given by \eqref{eq:horseshoe}.
Each fixed symbol depends on only finitely many digits. Continuity
and both recurrences follow from the series and the choice of phase.

For a fixed address the points with different $w_0$ are connected
by Lipschitz segments of recurrent points, so use \eqref{eq:quadratic}.
If two orbits over $\theta_*$ have the same $z,w$ there, splice the
letters with negative indices of one to the letters with nonnegative
indices of the other. The $w$ equations still hold, and
\eqref{eq:horseshoe} gives valid strip coordinates. The new orbit
approaches the first orbit in negative time and the second in positive
time at section hits. To see precisely where recurrence enters, denote
the two original section points by $x,y$ and the spliced point by $q$.
Write $F$ for the return map. Choose independently $m_k,n_k\to\infty$
with $F^{-m_k}x\to x$ and $F^{n_k}y\to y$. By the two asymptotic
relations, $F^{-m_k}q\to x$ and $F^{n_k}q\to y$. Join $x$ to the first
point, follow the spliced orbit at zero cost, then join the second point
to $y$. The two connections cost at most
$C(d(x,F^{-m_k}q)+d(F^{n_k}q,y))$ by the unit-speed estimate in
Section~\ref{sec:action}. The elapsed time tends to infinity, giving
$h(x,y)=0$. Splicing in the opposite order gives $h(y,x)=0$.
Only the original orbits need to recur. This applies
both to different addresses over one point and to any other admissible
bi-recurrent input with matching $z,w$. For the latter, $z\in K$
follows from Lemma~\ref{lem:detection} on arbitrarily long zero-cost
blocks. The zero condition on $W$ ensures all strip and phase conditions.
\end{proof}

We will also need a version in which an arbitrarily small \emph{fixed}
tolerance is allowed on $U$, while the velocity cost must still tend
to zero.

\begin{lem}[Movement with a fixed tolerance]\label{lem:tolerance}
For every $\eta>0$ there is a finite $j$ and there are two bi-recurrent
section points $a_0,a_1$ over $o,e$ respectively with $U^{(j)}=0$
along their entire orbits. For every $\eps>0$ one can go from $a_0$
to $a_1$ along a finite path $\xi$ satisfying
\[
 U(\xi(s))\le\eta\quad\text{for all }s,\qquad
 \int|\dot\xi-V(\xi)|^2\dd s<\eps .
\]
The entire two endpoint orbits have $U\le\eta/4$.
\end{lem}
\begin{proof}
Choose $j$ with $\norm{U-U^{(j)}}_\infty<\eta/4$. For each address
use exactly the preceding construction with the truncated schedule,
$w_0=0$ and $z$ now anywhere in the open ball
$\mathcal O_\omega=B(\pi\omega,b^{-j-1})$. At every read in an order
$n\le j$ test there is at most an additional $b^n b^{-j-1}\le1/b$
of error relative to the construction at $\pi\omega$. All restrictions
are still satisfied, since the margin in the converse of
Lemma~\ref{lem:exact} exceeds this error. The returns retrace the same
operations and restore the starting state exactly. This also proves
the assertion inductively for nested insertions, using the initial
bound $\norm w_\infty\le4$ at each insertion. Thus the entire trajectories
have $U^{(j)}=0$ and both recurrences. The section points depend on $z$
by changing only that coordinate.

Within one such ball move along a line in arbitrarily many equal small
increments. At a given point take a long return and change its last unit
to end at the next point. By choosing the return error smaller than
the increment, the squared velocity cost is at most a constant times
the squared increment, and the entire corrected piece still meets
$U\le\eta$ by uniform continuity. Summing costs and refining gives
arbitrarily small cost. At a point common to two balls, the splicing
argument in Lemma~\ref{lem:codes} gives passage between the two
codes along orbits with $U^{(j)}=0$, up to vanishing corrections at both
ends. Make the corrections on fixed units of time, so $U\le\eta$ and
the squared velocity cost tends to zero. A finite chain of overlapping
balls joins the endpoint codes by connectedness of $K$. Indeed, distinct
components of the overlap graph would separate $K$, since every ball
meets $K$. Fix this chain before choosing the accuracy of the passages.
If there are $N$ segments and changes of code in total, give each a budget
$\eps/N$. On a segment of length $D$, taking $k$ equal steps costs at
most $CD^2/k$ in total. For large $k$ each corrected unit stays uniformly
close to an orbit on which $U\le\eta/4$. The same margin applies at
both ends of a change of code. Thus the finite concatenation satisfies
both bounds, with no restriction on how $N$ depends on $\eta$.
\end{proof}

\section{The interval quotient}\label{sec:base}

\begin{thm}\label{thm:base}
On the flat ten-torus $B$ of Section~\ref{sec:realization}, the
$C^\infty$ autonomous Tonelli Lagrangian
\[
 L_B(\xi,\dot\xi)=\tfrac12|\dot\xi-V(\xi)|^2+U(\xi)
\]
has critical value zero in class zero. Its entire Mather quotient is
homeomorphic to $[0,1]$. The inverse parameter from this quotient
to $[0,1]$ is Lipschitz. Every static class meets the support of a
minimizing measure and the zero-cost flow has no periodic orbit.
\end{thm}
\begin{proof}
Lemma~\ref{lem:codes} gives full zero-cost orbits and hence the
normalization. In the quotient the continuous assignment
$\omega\mapsto[p(\omega,0)]$ is constant on the fibers of $\pi$.
Since a continuous surjection from a compact space to a Hausdorff space
is a quotient map, this gives a continuous map from $K$. By
\eqref{eq:chargebase} and boundedness of $U$, for any two codes
$x,x'$ over $z,z'$ we have
\begin{equation}\label{eq:lower}
 |\tau(z')-\tau(z)|\le C h_B(x,x').
\end{equation}
Indeed $D\le C\int L_B$. This proves injectivity and the Lipschitz
property for the inverse parameter.

Each static class is closed and invariant by Lemma~\ref{lem:action}.
Its intersection with the section is a nonempty compact invariant
set for the return homeomorphism. It contains a minimal compact invariant
subset, by taking a minimal element under inclusion using compactness.
Every point of a minimal set is recurrent in both directions, since
its forward and backward limit sets are nonempty invariant compact
subsets. Its projection to $\theta$ is the entire circle by irrationality.
Thus this class contains a bi-recurrent point over $\theta_*$. By
Lemma~\ref{lem:codes} it is one of the classes just constructed.

Time averages on a class yield an invariant probability of zero cost
on its velocity graph. This graph is invariant under the Euler--Lagrange
flow on the class, since both first derivatives of the nonnegative
integrand vanish along its zero-cost trajectories. Such a probability
minimizes the action. Finally periodicity would require a return after
an integer number of turns of $t$, contrary to irrationality of $\alpha$.
\end{proof}

\begin{cor}\label{cor:cube}
For each positive integer $k$ a smooth autonomous Tonelli Lagrangian
on a torus of dimension $10k$ has Mather quotient homeomorphic to
$[0,1]^k$. The quotient has positive $k$-dimensional Hausdorff measure.
\end{cor}
\begin{proof}
Take the sum of the $k$ Lagrangians on independent factors. Projection
to each factor gives the lower bound on each inverse coordinate by
\eqref{eq:lower}. For synchronization, let $a$ be any Aubry point for a cost
of the form \eqref{eq:cost}. From each point of its compact class one
can reach $a$ with cost $<\eps$ in time at most $C_\eps$, uniformly
by compactness and short connections. Follow the zero-cost orbit from
$a$ to its position at time $T-C_\eps$ and choose such a return of
duration $s\le C_\eps$. Traverse the first orbit piece in time $T-s$.
Its cost is $O(C_\eps^2/(T-C_\eps))$. This proves $A_T(a,a)\to0$.
Appending a fixed path from $a$ to $y$ with cost close to $\Phi(a,y)$
proves $A_T(a,y)\to h(a,y)$. Since costs at prescribed time add, the
product has exactly the product Aubry set and the sum quotient metric.
The Lipschitz surjection to the Euclidean cube gives the measure claim.
\end{proof}

\section{A vector field without a potential}\label{sec:flow}

We now encode the cost in a smooth vector field and give the flow a
single chain component. Let
\[
 P=B\times(\R/4\Z)^2,\qquad q\in(\R/4\Z)^2,\qquad
 r=2|q|^2-1\quad (|q|\le1).
\]
Use the Euclidean unit disk in the indicated chart. The two closed
connected sets
\[
 S_-=B\times\{0\},\qquad S_+=B\times\{|q|\ge1\}
\]
will consist of stationary points. In the annulus $0<|q|<1$ let
$\varphi$ be the direction of $q$. Choose smooth functions $f_0,f_1\ge0$
of $z$ with unique zeros $o,e$ respectively. For instance use sums of
squared sines of half angular differences. Let $\psi(s)=\exp(-1/s^2)$
for $s>0$ and zero otherwise. Put
\begin{equation}\label{eq:R}
 R(\xi,r)=U(\xi)+r^2 f_0(z)f_1(z)
              +\psi(r)f_0(z)+\psi(-r)f_1(z).
\end{equation}
Choose $\lambda$ positive inside $(-1,1)$, flat and zero at and beyond
both ends, and identically one for $|r|\le1/2$.
On the annulus define vector fields on $P$ by
\begin{equation}\label{eq:XY}
 X=(\lambda(r)V(\xi),\,\lambda(r)q R(\xi,r)),\qquad
 Y=(0,\,\lambda(r)q(2\cos\varphi-r\sin\varphi)).
\end{equation}
Extend both by zero on $S_-\cup S_+$. Flatness gives smoothness, including
at the disk center where angle derivatives grow at most polynomially.
Write $X_c=X+cY$. The angle is constant along each orbit in the annulus
and there
\begin{equation}\label{eq:radial}
 \dot r=2(1+r)\lambda(r)\big(R(\xi,r)+c(2\cos\varphi-r\sin\varphi)\big).
\end{equation}

We study the Ma\~n\'e Lagrangian $L_X(x,v)=\tfrac12|v-X(x)|^2$ for the
flat metric on $P$. Constants solve the critical equation in class zero.
The next two lemmas identify all possible classes and separate their
parameters.

\begin{lem}\label{lem:image}
The quotient for $L_X$ is a continuous image of $[0,1]$. A representative
for parameter $s$ is obtained by taking $p(\omega,0)$ over $\gamma(s)$,
$t=0$, $r=0$ and any direction $\varphi$. Parameter $0$ has the class
of $S_+$ and parameter $1$ the class of $S_-$.
\end{lem}
\begin{proof}
At $r=0$ the full zero-cost orbits of the preceding construction with
$U=0$ lift to $X$ orbits. The splicing and Lipschitz segment arguments of
Lemma~\ref{lem:codes} apply directly at this fixed radius. Changing the
direction is a Lipschitz path of recurrent points and hence does not
change class. Thus the continuous map from the address space descends
to $[0,1]$ as in Theorem~\ref{thm:base}.

At $z=o$ with $U=0$ on the whole base trajectory, $R=0$ at every
$r\ge0$. At $z=e$ the same holds at every $r\le0$. The representatives
at those endpoints therefore lift at all these radii, with constant
time rescaling by $\lambda(r)$ in the interior. Moving along the straight
radius gives a Lipschitz path of recurrent points all the way to the
stationary region. Each of $S_+$ and $S_-$ is connected by piecewise
smooth stationary paths.

Finally every static class contains a minimal compact invariant set
for $X$, by Lemma~\ref{lem:action} and compactness. If it misses the
stationary sets, the radius, nondecreasing along orbits, is constant
on the minimal set by recurrence and density. Thus $R=0$, so $U=0$
and at a nonzero $r$ the corresponding endpoint condition on $z$ holds.
Intersect with the time section and take a minimal set of its return
map. As before it contains a bi-recurrent point over $\theta_*$.
Lemma~\ref{lem:codes} uses only splicing at fixed $z$ and segments in
$w$ at fixed $z$. Its argument therefore lifts at this radius and
direction, with positive constant time rescaling. This proves surjectivity.
\end{proof}

\section{A lower bound independent of duration}\label{sec:wall}

The following elementary estimate explains the exponent eight in
\eqref{eq:basecost}. It converts drift in a scalar variable into a
penalty on the other variables without restricting the time of travel.

\begin{lem}[Scalar drift estimate]\label{lem:scalar}
On a region with smooth bounded coordinates and bounded first derivatives
suppose a smooth bounded vector field $X$ and smooth $U\ge0,r$ satisfy
\[
 Xr\ge c_0(r^2+U),\qquad c_0>0 .
\]
Then there is a smooth $F$ with $|F|\le C |r|$ such that
\[
 XF\ge c(r^4+U^8),\qquad |dF|^2\le C(r^4+U^8).
\]
In particular, for a path entirely in this region,
\begin{equation}\label{eq:drift}
 \int(r^4+U^8)\dd s
 \le C\left(|r_{\rm start}|+|r_{\rm end}|+
                      \int|\dot x-X(x)|^2\dd s\right).
\end{equation}
\end{lem}
\begin{proof}
Take $F=r^3/3+\beta rU^7$ for a sufficiently small fixed $\beta>0$.
Then
\[
 XF\ge c_0(r^4+\beta U^8)-C\beta |r|U^6 .
\]
Young's inequality gives $C |r|U^6\le(c_0/2)U^8+C' r^4$.
The gradient bound follows by squaring the terms $r^2$, $U^7$
and $rU^6$, using boundedness. Along the path the possible loss
$|dF|\,|\dot x-X|$ is absorbed by half the lower bound and a constant
times the squared error. Integration proves \eqref{eq:drift}.
\end{proof}

\begin{thm}\label{thm:flow}
For the $C^\infty$ vector field $X$ in \eqref{eq:XY} on the twelve-torus
the Mather quotient of $L_X$ is homeomorphic to $[0,1]$. If $s<t$ the
Peierls cost from the representative of $s$ to that of $t$ in
Lemma~\ref{lem:image} is strictly positive.
\end{thm}
\begin{proof}
Write $z_s=\gamma(s)$ and $z_t=\gamma(t)$. Suppose arbitrarily small
squared velocity cost suffices to go between these representatives,
both at $r=0$. Fix disjoint closed neighborhoods $N_0,N_1$ of $o,e$
in $Z$ such that the compact sets
\[
 A_0=N_0\cup\{z_s\},\qquad A_1=N_1\cup\{z_t\}
\]
are disjoint and
$\max\tau(A_0\cap K)<\min\tau(A_1\cap K)$. This is possible by
\eqref{eq:bi}. Extend $r$ continuously by $1$ outside the disk.

Fix $0<\delta<1/2$. In a candidate path take its last visit to
$r=\delta$, using the start if there is none. From there take the
first subsequent visit to $r=-\delta$, using the end if there is none.
This portion stays in $|r|\le\delta$. If its starting level is $\delta$,
the descent to $\delta/2$ must meet $z\in N_0$ when the cost is sufficiently
small depending on $\delta$. Indeed outside $N_0$ in this closed band
$Xr$ is bounded below by some $m_\delta>0$ by the term $\psi(r)f_0$.
On a descent of duration $\ell$ and squared error $E$ the inequality
\[
 \delta/2+m_\delta\ell\le C\sqrt{\ell E}
\]
would force a positive cost. Similarly any final descent from $-\delta/2$
to $-\delta$ must visit $N_1$ in that band. Use the first positive
half-level hit and the last negative half-level hit so the two visits
are ordered. For a missing descent the corresponding original endpoint
already lies over $A_0$ or $A_1$.

We have thus found, in $|r|\le\delta$, a portion from $A_0$ to $A_1$.
Stop at its first hit of $A_1$ and start at its last preceding hit of
$A_0$. In the open interval between them the $z$ coordinate avoids
$N_0\cup N_1$. Therefore $Xr\ge c_0(r^2+U)$ by
\eqref{eq:R}--\eqref{eq:radial}, with $c_0$ independent of $\delta$,
and $\dot\xi=V(\xi)$ for the uncontrolled field, since $\lambda=1$
there. Lemma~\ref{lem:scalar} shows that the base path on this interval
has
\begin{equation}\label{eq:middle}
 D(\xi)\le C(\delta+E_{\rm total}).
\end{equation}

Take $\delta\downarrow0$, choosing each total cost small enough for both
descent tests and tending to zero. The selected portions have durations
tending to infinity because $d(A_0,A_1)>0$ and $Xz=0$. Their base costs
tend to zero by \eqref{eq:middle}. Proposition~\ref{prop:core}(2) implies,
on passing to a subsequence, that the two limiting $z$ endpoints are
in $K$ with equal $\tau$ values. This contradicts the choice of
$A_0,A_1$. It proves positivity even for the free-time infimum.
Lemma~\ref{lem:image} now gives a continuous bijection from a compact
interval onto the metric quotient, hence a homeomorphism.
\end{proof}

\section{Chain recurrence and a perturbation}\label{sec:motion}

An $(\eps,T)$ chain is a finite sequence of flow segments of durations
at least $T$, each followed by a jump of size less than $\eps$ to
the next starting point or to the specified target. Chain transitivity
means that all ordered pairs can be joined for every $\eps,T>0$.

\begin{thm}\label{thm:fathi}
Every point of $P$ is chain recurrent for $X$, and the flow is chain
transitive. Nevertheless $\cA_X\ne P$ and there are nonconstant backward
weak KAM solutions for $L_X$ at zero. These conclusions also hold for
the nowhere vanishing vector field $(X,1)$ on $P\times\T$.
\end{thm}
\begin{proof}
A pair with zero Peierls cost for $L_X$ can be joined by
$(\eps,T)$ chains. Indeed divide a long path of small cost into intervals
of lengths in $[T,2T]$. On each, the exact orbit from the starting point
has endpoint error at most $C_T$ times the square root of the total cost.
Fix $\eps,T$. Mutual chain accessibility is therefore an equivalence
relation on $\cA_X$ containing each static class. Its equivalence classes
are relatively open, by continuity of a first flow segment under changes
of its starting point and the strict last jump inequality. Their images
are open in the quotient, since the continuous surjection from a compact
space to this metric space is a quotient map. Connectedness from
Theorem~\ref{thm:flow} gives a single equivalence class there.

From any point in the annulus one can reach $S_+$ at arbitrarily small
cost. Add a constant outward speed $\sigma>0$ in the radial unit direction,
keeping the other equations, and stop at radius one. The duration is
at most $1/\sigma$ and the squared cost at most $\sigma$. In reversed
time the same argument reaches $S_-$ by an inward speed. Waiting at these
stationary sets gives arbitrarily long paths. Thus any point can chain
to $S_+$ and be reached by chains from $S_-$. This proves chain transitivity.

Choose $z$ outside the box $\norm z_\infty\le2$ and any point of the
annulus over this $z$. Its forward and backward limit sets lie in
$S_+$ and $S_-$ respectively. Indeed an interior limiting radius would
give an invariant set at that radius with $R=0$, since the radius is
monotone. At $r\ne0$ this contradicts the choice of $z$. At $r=0$ it
would require an entire $V$ orbit with $U=0$ outside the admissible box,
which is impossible at a section visit. Such a point cannot belong
to $\cA_X$, for its closed invariant static class would contain points
of both distinct endpoint classes. This excludes an open set.
By Lemma~\ref{lem:action} the function $\Phi(a,\cdot)$ for $a\in S_+$
is a nonconstant solution, since it vanishes at $a$ and is positive on
$S_-$.

For the product, the additional circle may follow speed one with any
desired endpoint correction of size at most $1/2$ spread evenly over
a long travel time. This adds cost $O(1/T_*)$ in duration $T_*$. It
follows by projection and this upper bound that the Peierls cost is
exactly the base cost. Thus the quotient and the preceding chain
argument are unchanged.
\end{proof}

\begin{thm}\label{thm:perturb}
For every real $c\ne0$, the Peierls cost of $L_{X_c}$ vanishes on
$P\times P$. In particular the projected Aubry set is the whole torus
and the quotient is one point.
\end{thm}
\begin{proof}
Write $\kappa=|c|$. On the stationary sets all connections within
each set are arbitrarily cheap by moving slowly. From any point of the
annulus we can still reach $S_+$ at arbitrarily small cost, and likewise
reach the point from $S_-$. To see this, rotate the direction of $q$
slowly to one with $\cos\varphi=\operatorname{sign}(c)$, following
the other equations of $X_c$ exactly. A rotation at speed at most
$\sigma$ through at most $2\pi$ costs at most $2\pi\sigma$ in squared
velocity error since $|q|\le1$. The smooth radial equation keeps the
orbit in the open annulus for finite time. At the final direction its
radial speed is nonnegative, so apply the extra outward speed used above.
Use the reverse field and the same target direction to reach the inner
stationary set in backward time. These arguments also give passage from
$S_-$ to $S_+$, starting in a favorable direction and using the extra
speed from the center.

It remains to pass from $S_+$ to $S_-$. Choose the direction
$\sin\varphi=\operatorname{sign}(c)$, so the added term in the parentheses
of \eqref{eq:radial} is $-\kappa r$. Uniformly for $|r|\le1/2$ we have
\[
 0\le R(\xi,r)\le U(\xi)+C r^2 .
\]
Choose $0<d<1/4$ with $Cd^2<\kappa d/4$, and
$0<\eta<\kappa d/4$. For any base path with $U\le\eta$, the closed
interval $[-d,d]$ is forward invariant under the radial equation
in this direction, by strict inward signs at its ends. Throughout it
$\lambda=1$.

Use the endpoint states $a_0,a_1$ from Lemma~\ref{lem:tolerance}.
Start at the outer boundary with base $a_0$ and the chosen direction.
While $r\ge d$, follow the base equation exactly and add an inward
radial speed $\sigma$. The base follows the $a_0$ orbit with a time
change and $z=o$, so $R=U\le\eta/4$ here. The uncontrolled radial
component is inward or zero. The squared cost to enter the interval
is at most $\sigma$. Stop the extra speed there. Wait for a return
of the base arbitrarily near $a_0$ and correct its last unit to end
at $a_0$ itself. This costs arbitrarily little and preserves $U\le\eta$.
Throughout this correction solve the radial equation exactly along
the corrected base path. Now use Lemma~\ref{lem:tolerance} to reach
$a_1$ with $U\le\eta$ and arbitrarily small squared velocity cost,
again solving the radial equation along that path. The whole passage
stays in $[-d,d]$.

At $a_1$ rotate slowly from the current direction to
$\cos\varphi=-\operatorname{sign}(c)$ along the quarter circle on which
$c\cos\varphi\le0$ and $c\sin\varphi\ge0$. The base now follows the $a_1$
orbit with a time change and $z=e$. The upper bound $r\le d$ persists,
since at $r=d$ the added term satisfies
\[
 c(2\cos\varphi-d\sin\varphi)\le-\kappa d,
\]
and $R\le\eta/4+Cd^2$. No lower bound is needed. Once the rotation
ends the additional term is $-2\kappa$. For $r\le0$ one has
$R=U\le\eta/4$ by $z=e$, and for $0\le r\le d$ one has
$R\le\eta/4+Cd^2$. Hence the remaining radial speed is inward or zero.
A final added inward speed $\sigma$ reaches the center at squared cost
at most $\sigma$. All rotations and corrections can have arbitrarily
small total cost. The radial controls above are speeds in $|q|$,
so there is no singular cost at $q=0$.

Concatenation through the stationary sets and arbitrarily long waiting
there prove the assertion.
\end{proof}

\section{One Riemannian metric}\label{sec:metric}

On $M=P\times\T^2$ use angle coordinates $s,t'$ on the two additional
unit circles. Define a smooth Riemannian metric by
\begin{equation}\label{eq:metric}
 \norm{(v,a,b)}_g^2=|v-aX(x)-bY(x)|^2+a^2+b^2 .
\end{equation}
Let $L_g=\tfrac12\norm{\cdot}_g^2$, $\eta_c=\mathrm ds+c\,\mathrm dt'$.
The identity
\begin{equation}\label{eq:complete}
 L_g-\eta_c+\tfrac12(1+c^2)
 =\tfrac12\big(|v-aX-bY|^2+(a-1)^2+(b-c)^2\big)
\end{equation}
shows that $\alpha_g([\eta_c])=(1+c^2)/2$. The right side vanishes
on the velocity graph $(X_c,1,c)$ and is uniformly comparable to
$|v-X_c|^2+(a-1)^2+(b-c)^2$. Indeed the corresponding linear shear
and its inverse are uniformly bounded on the compact base.

\begin{thm}\label{thm:metric}
For the metric \eqref{eq:metric} on the fourteen-torus the following
statements hold.
\begin{enumerate}
\item At the integral class $[\eta_0]$ the projected Aubry set is proper
and the Mather quotient is homeomorphic to an interval. At every
$[\eta_c]$ with $c\ne0$, the projected Aubry set is all of $M$ and the
quotient is one point.
\item The projected and lifted Aubry sets are not upper semicontinuous
as functions of cohomology. The union of the lifted Aubry sets over
\emph{all} cohomology classes, the tiered Aubry set of $L_g$, is not
closed in $TM$.
\end{enumerate}
\end{thm}
\begin{proof}
Projection of a path bounds the base cost from below up to a fixed
factor as in \eqref{eq:complete}. Conversely lift any long base path,
using speeds $1,c$ with endpoint corrections of order inverse duration.
The resulting normalized cost is bounded by a constant times the base
cost plus $O(1/T_*)$. Thus the Peierls costs upstairs and on $P$ are
comparable under projection. Use Theorems~\ref{thm:flow},
\ref{thm:fathi} and \ref{thm:perturb}. In particular the upstairs
projected sets are the corresponding products with $\T^2$.

We recall two standard facts about the lifted Aubry set
\cite{FFR,Arnaud}. Its orbits calibrate critical weak KAM solutions,
so the normalized action over a positive time equals the increment
of a bounded function. Above a projected Aubry point the velocity is
determined by the differential of any critical subsolution via the
Legendre transform. For \eqref{eq:complete} one may use the constant
subsolution, giving precisely $(X_c,1,c)$. Equivalently, a static orbit
for a nonnegative normalized integrand has zero action on every segment,
as its action equals minus the free-time cost of returning.

Choose $x\in P$ in the annulus with $z$ outside the admissible box as
in Theorem~\ref{thm:fathi}, and fix the two added angles. The vectors
$(X_c(x),1,c)$ over this point for $c\ne0$ converge to
$\nu=(X(x),1,0)$, outside the lifted Aubry set at $[\eta_0]$. To verify
the assertion about the entire union we must exclude membership at every
other class as well.

Suppose $\nu$ were in the lifted Aubry set for a constant one-form
$\sigma$ representing some class, and denote its $\mathrm ds$ coefficient
by $\sigma_s$. The geodesic starting at $\nu$ follows the velocity graph
$(X,1,0)$, because both first derivatives of the normalized integrand in
\eqref{eq:complete} vanish along that graph for $c=0$. Along this
trajectory $L_g=1/2$ and the velocity in $P$ tends to zero since the
forward limit set lies in $S_+$. Dividing the calibration identity
for $\sigma$ by time gives
\[
 \alpha_g([\sigma])=\sigma_s-\tfrac12 .
\]
On the stationary region over $S_+$ the metric is the product flat
metric. Moving only in $s$ at speed $\sigma_s$ gives
$\alpha_g([\sigma])\ge\sigma_s^2/2$, by boundedness of a dominated
function along arbitrarily long paths. Thus $\sigma_s=1$.
For every other coordinate there is a full coordinate circle in that
region. For the two disk coordinates choose the transverse coordinate
outside the disk. Move along such a circle at any speed $d$ and in $s$
at speed one. The same domination bound gives
$d^2/2-\sigma_i d\ge0$ for every $d$. Hence $\sigma_i=0$ for each
remaining coefficient. This forces $\sigma=\eta_0$, already excluded.
\end{proof}

The same proof with only the $s$ circle and the metric
$|v-aX|^2+a^2$ gives a Riemannian example with interval quotient
on a thirteen-torus. The second circle in \eqref{eq:metric} allows
one to see the discontinuity by varying a closed form while leaving
the Lagrangian fixed.

\section{Metric size and regularity}\label{sec:dimension}

The small extra exclusion in the proof of Lemma~\ref{lem:schedule}
gives an exact Hausdorff dimension for the examples. Write $d_*(s,t)$
for any of the three quotient metrics on the parameter interval
(Theorems~\ref{thm:base}, \ref{thm:flow}, \ref{thm:metric} at $c=0$).

\begin{thm}\label{thm:dimension}
For every compact interval $J\subset(0,1)$ and $2<q<p=9/4$,
\begin{equation}\label{eq:metricbounds}
 c_{q,J}|s-t|^{q/p}\le d_*(s,t)\le C |s-t|^{2/p}
 \qquad(s,t\in J).
\end{equation}
The upper bound holds on $[0,1]$ in all three examples. The lower
bound holds there too for $L_B$. Each quotient has Hausdorff dimension
$9/8$, and every nontrivial subarc has this dimension.
\end{thm}
\begin{proof}
We can and do choose $\theta_*$ also satisfying the following property.
For all sufficiently large $n$, no slot between times $-n$ and $n$
belongs to a test of order $>n$. This follows by the first
Borel--Cantelli lemma since
$\sum_n(2n+1)\sum_{j>n}2L_j\delta_j<\infty$.
Consequently if two addresses have their first $n$ digits in common,
the canonical representatives with $w_0=0$ agree in their letters
on that window. Their distance in the ambient torus is at most
$C(b^{-n}+H^{-n})$ by \eqref{eq:horseshoe}. The same holds for
their radial lifts with fixed direction. As $H>b$, the quotient
diameter of each level-$n$ parameter interval is at most $C b^{-2n}$
by \eqref{eq:quadratic}, including the endpoints by either suitable
address. Any two parameters at distance at most $M^{-n}$ lie in at
most two adjacent such intervals. This gives the upper bound. The
metric lift in Section~\ref{sec:metric} changes it by at most a fixed
factor.

For the other direction, the largest inserted test in a stage-$n$
occurrence has order at most $\sqrt n$. The cumulative exponents of
the linear parts on $w$ never exceed zero and return to zero at the end
of every complete test, by induction. At any slot of the outer test at
most one maximal insertion is partially traversed. Its entire length
is at most $5\sqrt n$. Thus any segment product in \eqref{eq:replay}
has norm at most $b^{n+1+5\sqrt n}$. The proof of
Lemma~\ref{lem:detection} now works with the larger threshold for
large $n$
\[
 e_n'=b^{-2n-12\sqrt n}.
\]
Indeed the error is bounded by $C n^7 b^{1-\sqrt n}$ and the
clock and penalty inequalities still hold. Apply
Theorem~\ref{thm:charge} with exponent $q$ and with the metric
$|s-t|^{q/p}$ on the range of $\tau$ instead of absolute value.
Its proof uses only the triangle inequality and
$|\tau(k)-\tau(k')|^{q/p}\le C d(k,k')^q$.
The sum in \eqref{eq:budget} converges since $q>2$. This gives
\eqref{eq:chargebase} with left side raised to $q/p$ and proves the
lower bound for $L_B$.

For $L_X$ each static class at an interior parameter lies entirely in
$r=0$ over its own $z$. In fact any point with $r>0$ would have a
forward limit class at the outer stationary set or over $o$ at
positive radius, by monotonicity and \eqref{eq:R}. Both are the
endpoint class by the same minimal-set argument as in
Lemma~\ref{lem:image}. Use backward time for $r<0$. At $r=0$ on
a class confined there, $z$ is constant along each orbit. Applying
the minimal-set argument in its orbit closure identifies its parameter.

Choose an open neighborhood of these classes for $s\in J$ on which
$|r|<1/2$ and $f_0f_1$ is bounded below by a positive constant.
Sufficiently cheap paths between the canonical representatives for
$s,t\in J$ with $|s-t|$ sufficiently small stay in this neighborhood.
Otherwise take a sequence of costs and parameter distances tending
to zero with an intermediate point outside. Pass to limits of the
endpoints and the intermediate point. The endpoints are in the same
class by continuity. The two parts of the path give zero free-time
costs in succession by continuity of $\Phi$. Concatenating with
arbitrarily long returns in the endpoint class puts the intermediate
limit in it too, a contradiction. On the neighborhood
\eqref{eq:drift} bounds the entire base cost by the squared velocity
cost, since both endpoint radii have $r=0$. The improved
\eqref{eq:chargebase} applies. Costs bounded below by a fixed positive
constant are harmless, and separated parameter pairs are covered by
compactness and injectivity. This proves \eqref{eq:metricbounds}.
Use comparability for the metric lift. The bounds imply dimension
at most $p/2$ and at least $p/q$ on any nontrivial interior subinterval.
Let $q\downarrow2$.
\end{proof}

\begin{cor}\label{cor:smooth}
For the chain-transitive field $X$ every $C^{2,\beta}$ critical
subsolution, $1/4<\beta\le1$, is constant. In particular no smooth
critical subsolution is strict off the Aubry set, even though a smooth
critical solution exists.
\end{cor}
\begin{proof}
For such a function $u$ the inequality is
$Xu+\tfrac12|Du|^2\le0$. Thus $u$ is dominated by the action by
integration and is constant on each static class. Since the classes
are invariant, $Du=0$ there. For two nearby points $x,y$ of the
Aubry set Taylor's formula from $x$, using $Du(y)=Du(x)=0$, gives
$|u(y)-u(x)|\le C d(x,y)^{2+\beta}$. Indeed the first derivative
expansion bounds $|D^2u(x)(y-x)|$ by $C d(x,y)^{1+\beta}$ in flat
coordinates. On each level-$n$ parameter interval the two endpoints
can be represented at distance $O(b^{-n})$ as above. Summing over
the $b^{pn}$ intervals, or any consecutive portion, proves equality
of the values on the entire quotient as $2+\beta>p$.
The forward and backward limit sets of each orbit contain recurrent
points, by existence of compact minimal subsets. These points are
Aubry. Since $u$ is nonincreasing on each orbit and its two limiting
values agree, it is constant everywhere.
\end{proof}

\smallhead{Scope}
These examples concern high-dimensional smooth systems. They do not
settle the smallest possible dimension, the real analytic case, or
generic diffusion. The construction depends essentially on arbitrarily
fine smooth prescriptions. The estimates use the strict summability
in \eqref{eq:budget}. They do not decide whether a smooth example can
have quotient isometric to a Euclidean interval.

\section{Which spaces occur as smooth quotients?}\label{sec:universal}

The construction also gives a topological classification. We first prove
a version in which the Riemannian metric is fixed and only one real
cohomology parameter varies. Write $\Gamma_y=\{s:(y,s)\in\Gamma\}$.

\begin{thm}[Prescribed closed families]\label{thm:universal}
Let $k\ge1$ and let $\Gamma\subset\T\times[0,1]^k$ be closed with
every fiber nonempty. On a torus of dimension $10k+3$ there exists a
smooth Riemannian metric, arbitrarily close in $C^\infty$ to a fixed
flat metric, with the following properties. For two last circle
coordinates $\sigma_1,\sigma_2$,
\begin{enumerate}
\item the Mather $\alpha$ function on the plane of classes
$w_1\,\mathrm d\sigma_1+w_2\,\mathrm d\sigma_2$ equals $|w|^2/2$;
\item at $w=(1,c)$ the entire quotient is homeomorphic to $\Gamma_y$,
where $y=\pi^{-1}\arctan c\bmod 1$ and $\pi$ here denotes the circle
constant;
\item in those parameters, for each $2<q<p=9/4$, its metric satisfies
\begin{equation}\label{eq:fibermetric}
 C_q^{-1}|s-t|^{q/p}\le d_{\Gamma_y}(s,t)\le C |s-t|^{2/p}.
\end{equation}
In particular the Hausdorff dimension is exactly $9/8$ times the
Euclidean Hausdorff dimension of $\Gamma_y$.
\end{enumerate}
\end{thm}

\smallhead{A fact about slices}
Fix $z\in K$. On the subtorus $B_z$ obtained by fixing that coordinate
use $V,U$ restricted to it. Its Aubry set is nonempty and has a single
static class. Indeed the orbits of Lemma~\ref{lem:codes} over $z$ lie
entirely in the slice. Every class of the restricted system meets the
section over $\theta_*$ in a bi-recurrent point by the same minimal-set
argument as in Theorem~\ref{thm:base}. Splicing, moving $w_0$ and small
endpoint corrections in that lemma all work in the slice. In particular
the cost at prescribed large times between any two recurrent points of
entire zero-cost trajectories there tends to zero by the synchronization
argument of Corollary~\ref{cor:cube}. The same holds for
$|\dot\xi-\eps V|^2+U$ for each fixed $\eps>0$, by a constant time change
and comparison by positive factors.

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
Use $k$ copies of $B$ with variable $\xi$, base field
$\mathbf V=(V_1,\ldots,V_k)$ and invariant coordinate $z=(z_1,\ldots,z_k)$.
Write $G(s)=(\gamma(s_1),\ldots,\gamma(s_k))$. Take a nonnegative smooth
function $W_\Gamma(y,z)$ on $\T\times Z^k$ zero exactly on the compact
image of $\Gamma$ by $(y,s)\mapsto(y,G(s))$. The bump construction in
Section~\ref{sec:realization} applies. Define
\[
 U_*=\sum_i U_i+W_\Gamma(y,z),\qquad
 A=(1-\delta U_*)I_2-\delta P(y),
\]
where $P(y)$ is orthogonal projection onto the line perpendicular to
$(\cos\pi y,\sin\pi y)$, a smooth period-one matrix. Choose $\delta>0$
small enough that $A\ge I_2/2$. Add the variable $y\in\T$ and the two
unit circles of velocities $u=(u_1,u_2)$. The metric is given by
\begin{equation}\label{eq:unimetric}
 g(v,\dot y,u)=|v-\eps u_1\mathbf V|^2+\dot y^2+u^\top A^{-1}u,
\end{equation}
where $g$ denotes squared norm. For $\eps,\delta\downarrow0$ these
metrics converge in $C^\infty$ to the product flat metric. Completing
the square gives
\begin{align}
 2(L_g-w\cdot u+|w|^2/2)
  ={}&|v-\eps u_1\mathbf V|^2+\dot y^2+(u-Aw)^\top A^{-1}(u-Aw)
    \nonumber\\
     &+\delta\big(|w|^2 U_*+|P(y)w|^2\big).\label{eq:uniidentity}
\end{align}
For every $w\ne0$, choose $y$ with $P(y)w=0$, a point in $\Gamma_y$,
and its product of canonical orbits. Run this product at speed factor
$\eps w_1$ with $u=w$ and $y$ constant. This gives a full zero-cost
trajectory even for $w_1=0$. At $w=0$ use a constant trajectory.
This proves (1).

Fix $w=(1,c)$ and let $y_*$ be the indicated selector.
The expression in \eqref{eq:uniidentity} is comparable above and below to
\begin{equation}\label{eq:unicompare}
 |v-\eps\mathbf V|^2+\dot y^2+|u-w|^2+
 \sum_i U_i+W_\Gamma(y,z)+|P(y)w|^2 .
\end{equation}
Indeed $|(I_2-A)w|\le\delta(U_*|w|+|P(y)w|)$ and $U_*$ is bounded.
Comparison of nonnegative costs preserves zero Peierls costs and
compares their quotient metrics.

Use \eqref{eq:unicompare} to identify the classes. The canonical states
over $z=G(s)$, $s\in\Gamma_{y_*}$, with $y=y_*$ and arbitrary cyclic
coordinates are Aubry points. In fact any two products of recurrent
zero-cost base points over this fixed $z$ have zero Peierls cost between
them upstairs. Use the slice fact, synchronize the factors, keep
$y,z$ fixed, and distribute the cyclic endpoint corrections over the
whole time. This also proves that choosing different addresses never
splits a class.

Each static class contains a recurrent point by compact invariance
for the cost \eqref{eq:unicompare} and existence of a minimal subset.
Along its orbit every term in that expression is zero. Thus $y=y_*$,
$z=G(s)$ for some $s\in\Gamma_{y_*}$, and the base projections are
recurrent zero-cost points of their respective slices. This proves
surjectivity. Projection of costs and constant time rescaling give
the lower estimate in \eqref{eq:fibermetric} in each factor by
Theorem~\ref{thm:dimension}, hence for their finite product.
This proves injectivity as well.

\smallhead{Crossing a gap}
For the upper bound we cannot assume that intermediate subdivision
points belong to $\Gamma_{y_*}$. Use the canonical representatives
with $w_0=0$ in the notation of Lemma~\ref{lem:codes}, all at the
common free phase $\theta_*$. In each factor combine the negative
letters for $s$ with the nonnegative letters for $t$, and use
\eqref{eq:horseshoe} for the combined word. Use the original $z$ and
memory coordinates on each respective half. At the join, the memory
is zero from both sides and the two symbolic coordinates agree exactly.
The only jump is from $G(s)$ to $G(t)$. Each open half, with its own
one-sided endpoint, has zero penalty and follows the exact base flow.
In negative time the first half approaches the $s$ orbit at section
returns, and in positive time the second approaches the $t$ orbit.
The returns can be taken simultaneously in all factors by the common
phase and the address-independent recurrence in Section~\ref{sec:coding}.

Modify the last fixed unit on the first half to absorb the jump.
By the quadratic endpoint estimate of Section~\ref{sec:action} the cost
is at most $C |G(s)-G(t)|^2$ for a small jump. For larger jumps increase
the constant, using bounded cost of a unit connection on a compact
space. The penalty $W_\Gamma$ obeys the same quadratic estimate since
it is smooth, nonnegative and zero all along the original half orbit.
At the two far ends use vanishing corrections from the simultaneous
returns, and correct the cyclic angles over the full duration as above.
The reverse construction works as well. This proves the upper estimate
by \eqref{eq:bi}. The dimension identity follows by the two H\"older
bounds and $q\downarrow2$.
\end{proof}

\begin{thm}[Topological classification]\label{thm:classify}
The homeomorphism types of Mather quotients of smooth autonomous
Tonelli Lagrangians on closed connected manifolds, allowing all dimensions
and classes, are precisely the nonempty compact metrizable spaces of
finite covering dimension. For each fixed $d\ge0$, one smooth Riemannian
metric on a torus of dimension $20d+13$ realizes all such spaces of
dimension at most $d$ by varying a class on a line.
\end{thm}
\begin{proof}
The projected Aubry set is nonempty compact by standard Aubry--Mather
theory \cite{FFR}. Its map to the quotient is Lipschitz. Indeed append
short unit-speed connections at the ends of nearly minimizing long
loops, using boundedness of the normalized integrand on the unit sphere
bundle. The quotient thus has finite Hausdorff dimension, so also
finite covering dimension by the dimension inequality \cite{HW}.

Conversely every compact metrizable space of covering dimension at most
$d$ embeds in $[0,1]^k$ for $k=2d+1$ by the Menger--N\"obeling theorem
\cite{Munkres}. We construct a \emph{single} closed family realizing all
nonempty compact subsets of this cube. Take a copy $C$ of the binary
sequence space in a Cantor subset of $(0,1/4)\subset\T$. For the code
$(b_i)$ of $y\in C$ let
\[
 F_y=[0,1]^k\ \setminus\!\!\bigcup_{i:b_i=1} O_i
\]
for a countable open base $(O_i)$ of the cube. This gives a closed graph
over $C$, since exclusion of a point is witnessed by an open condition
on a single digit and on that point. All nonempty compact subsets occur.
The subset $D\subset C$ of codes with nonempty fiber is compact by
projection. Extend to the circle by putting
\[
 \Gamma_y=\bigcup\{F_v:v\in D,\ d(y,v)=d(y,D)\}.
\]
This graph is closed by compactness, has nonempty fibers everywhere
and preserves the fibers at $D$. Apply Theorem~\ref{thm:universal}
with $c=\tan(\pi y)$ for $y\in D$. The dimension of the torus is
$10(2d+1)+3$.
\end{proof}

\begin{cor}\label{cor:pure}
The same classification holds if only Ma\~n\'e Lagrangians
$\tfrac12|v-X|^2$ of smooth vector fields on flat tori at class zero
are allowed. Here the field may depend on the target space.
\end{cor}
\begin{proof}
Realize the target as a compact subset $F\subset[0,1]^k$.
A singleton is given by the zero field on a connected torus. Otherwise
choose distinct $a,b_*\in F$. Use the construction of
Section~\ref{sec:flow} with the product base $B^k$, product field
$\mathbf V$, and penalty $\sum U_i+W_F(z)$ where $W_F$ is smooth,
nonnegative, and zero precisely on $G(F)$. In \eqref{eq:R} take
$f_0,f_1$ with unique zeros $G(a),G(b_*)$ on $Z^k$.

The canonical product orbits at $r=0$ give a continuous map from the
closed address preimage of $F$ to the quotient. Products of these
orbits are bi-recurrent by the common phase. At fixed $z$ any two
products of recurrent zero-cost base points are equivalent upstairs.
Indeed use the slice fact above, with constant $r$ and direction,
and pay the radial velocity error. Its square is bounded by a constant
times $\sum U_i$ since $R=\sum U_i$ there and the penalties are bounded.
The same reasoning works at an interior radius over either corresponding
end on its permitted side, rescaling time by the fixed positive
$\lambda(r)$. Thus the map descends continuously to $F$. The stationary
regions have the respective classes of $a,b_*$ by the radial segments
of recurrent points. Every class contains a minimal set. If this misses
the stationary regions then $r$ is constant, $R=0$, and each projected
base orbit in this minimal set is recurrent. This proves surjectivity.

For any two distinct $s,t\in F$ orient the pair so that $\{s,a\}$ and
$\{t,b_*\}$ are disjoint. This is possible because $a\ne b_*$ and
$s\ne t$. Take small closed neighborhoods of $G(a),G(b_*)$ so that
adding $G(s)$ to the first and $G(t)$ to the second gives disjoint
compact sets. Repeat the two descent estimates in
Theorem~\ref{thm:flow}. If the free-time infimum were zero, the middle
paths would have durations tending to infinity and $D$ tending to
zero in each base factor, by \eqref{eq:drift}. Proposition~\ref{prop:core}(2)
in each factor gives identical limiting $z$ endpoints, contradicting
disjointness. Thus the chosen orientation has positive cost and the
classes are distinct. Compactness proves the result.
\end{proof}

\par\medskip
\noindent{\small\textbf{Contributions.} AI agents developed the arguments and wrote the manuscript under Akram Younso’s direction. Lean checks the sampled path estimates and nested tests under their stated hypotheses. The classification is a written proof.
The \href{https://github.com/Aky-lab/smooth-mather-quotients/tree/v1.2/lean}{Lean sources and replay instructions}
list the geometric hypotheses supplied by the manuscript. See in particular
\texttt{Barrier.long\_barrier} and \texttt{Barrier.phrase\_test}.}
\par\medskip
\noindent{\small\textbf{Research support.}
To support this work with AI model access or computing resources, please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.}


\begingroup\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\raggedright
\bibitem{AIM}
S.~Bolotin (notes), \href{https://www.aimath.org/WWN/dynpde/articles/html/20a/}{Open problems},
American Institute of Mathematics, workshop on dynamical systems and
PDEs, questions 1--3.
\bibitem{Arnaud}
M.-C.~Arnaud, \emph{The tiered Aubry set for autonomous Lagrangian
functions}, \arx{0803.0626}.
\bibitem{Bernard}
P.~Bernard, \emph{On the Conley decomposition of Mather sets},
\arx{0807.1593}, especially Theorem 1 and Corollary 5.
\bibitem{FFR}
A.~Fathi, A.~Figalli and L.~Rifford, \emph{On the Hausdorff dimension
of the Mather quotient}, \arx{0711.1359}, especially pp.~4--6 and
Sections 2, 4 and 6.
\bibitem{HW}
W.~Hurewicz and H.~Wallman, \emph{Dimension Theory}, Princeton
University Press, 1941, Chapter VII.
\bibitem{Mather}
J.~N.~Mather, \href{https://doi.org/10.1017/S0143385704000446}{Examples of Aubry sets},
\emph{Ergodic Theory Dynam. Systems} \textbf{24} (2004), 1667--1723.
\bibitem{Munkres}
J.~R.~Munkres, \emph{Topology}, second edition, Prentice Hall, 2000,
Section 50.
\bibitem{Sorrentino}
A.~Sorrentino, \emph{On the total disconnectedness of the quotient
Aubry set}, \arx{0704.0129}.
\end{thebibliography}\endgroup
\end{document}